\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,enumitem,xcolor}
\usepackage{bookmark}
\definecolor{blueink}{HTML}{194660}
\definecolor{teal}{HTML}{096056}
\hypersetup{colorlinks=true,linkcolor=blueink,citecolor=teal,urlcolor=teal,
 pdftitle={Polynomial-time value approximation and near-optimal play in concurrent stochastic games},
 pdfauthor={Xuyang Peng},bookmarksopen=true,bookmarksopenlevel=1}
\input glyphtounicode
\setlist{leftmargin=*,topsep=4pt,itemsep=3pt,parsep=0pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}

\newcommand{\one}{\mathbf 1}
\newcommand{\val}{\operatorname{val}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\bits}{\operatorname{bits}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\norm}[1]{\lVert #1\rVert_\infty}
\title{Polynomial-time value approximation and near-optimal play\\ in concurrent stochastic games}
\author{Xuyang Peng}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We give a deterministic algorithm for finite two-player zero-sum stochastic games with simultaneous moves and perfect monitoring. It computes the value of the expected lower limit of the average reward at every state to additive error $2^{-b}$ in time polynomial in the binary input length and $b$. The same bound holds for parity objectives. For reachability we also compute stationary $2^{-b}$-optimal strategies for both players, with probabilities given by sparse dyadics. For the average reward we construct strategies that take polynomial time per stage in the input length, $b$ and the logarithm of the stage number. They work both for the infinite game and uniformly over sufficiently long finite horizons.

The main step is to approximate discounted values with polynomial dependence on the bit length of the exponent $E$ when the current reward has weight $2^{-E}$. We extend extremal price search to sparse binary demands. One search compares the state values through relatively rounded gaps. A second search rescales each local matrix game so that ordinary rational linear programs suffice. To construct strategies we restrict one action probability at a time, then use approximate discounted strategies on adaptive blocks of play.
\end{abstract}

\section{Introduction}

A matrix game can be solved by linear programming. What happens when each pair of actions also determines a lottery over the games to be played next? In a finite stochastic game the same states may recur indefinitely, and a player can respond to the entire history. Even with just two actions per player, probabilities far below the desired error in the value can decide the outcome. In concurrent reachability games both players can need doubly exponential patience, the reciprocal of the smallest positive action probability, for stationary play at constant accuracy \cite{CHI}. For average rewards the restriction to stationary play can itself cost a constant.

We study the following explicit model. At state $s$ of an $n$-state game, the maximizing and minimizing players independently choose actions $i\in I_s$ and $j\in J_s$ from nonempty finite sets. The stage reward is $r_{sij}$ and the next state has law $P_{sij,\cdot}$. All states and past actions are public. Strategies are behavioral and may depend on the full history. Write $r_t$ for the realized reward at stage $t$ and $\bar r_T=T^{-1}\sum_{t=1}^T r_t$. For a payoff $X$ the lower value at $s$ is $\sup_\sigma\inf_\tau\E_s^{\sigma,\tau}X$, and the upper value reverses the two extrema. Write $v_s$ for their common value for $X=\liminf_T\bar r_T$. By Mertens and Neyman \cite{MN,MNshort}, this is also the value for $\limsup_T\bar r_T$ and the limit of the normalized discounted values.

\begin{theorem}[Values]\label{thm:main}
Given the explicit rational tables of binary length $L$ and an integer $b\ge1$, one can compute a dyadic vector $y$ with $\norm{y-v}\le 2^{-b}$ in deterministic bit time $\poly(L,b)$. The same assertion holds for the probability of reaching a target set and for the probability that the least state priority occurring infinitely often is even.
\end{theorem}

This puts \textsc{CsgApproxValue} of Asadi and Chatterjee \cite[\S2]{AC} in FP, with the precision charged in bits. It also solves the additive gap problem by computing one more bit. Exact comparison with a rational threshold is a different problem, already PosSLP-hard for reachability \cite[Theorem~4.1]{AC}.

\begin{theorem}[Strategies]\label{thm:strat}
In the same model put $\eps=2^{-b}$.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item For reachability, stationary $\eps$-optimal strategies for both players, valid from every state, can be computed in deterministic time $\poly(L,b)$. Each probability is a sum of polynomially many signed powers of two with binary exponents.
\item For average rewards there are algorithms for both players with preprocessing time $\poly(L,b)$ and worst-case bit time $\poly(L,b,\log(t+1))$ at stage $t$, including sampling with fair bits and updating memory. Against every opponent, from every $s$, their respective guarantees are
\[
  \E_s\liminf_T\bar r_T\ge v_s-\eps,\qquad
  \E_s\limsup_T\bar r_T\le v_s+\eps .
\]
The same strategies give the respective bounds on $\E_s\bar r_T$ for all $T\ge 2^H$, where $H$ can be computed in binary in time $\poly(L,b)$.
\end{enumerate}
\end{theorem}

We use rewards in $[0,1]$ throughout the proofs unless stated otherwise. For arbitrary binary rationals, an affine change with power-of-two scale costs $O(L)$ extra precision bits. A reward depending also on the next state can be replaced by its conditional mean given $s,i,j$. The differences have mean zero conditional on the past and the actions, and their averages converge to zero almost surely by the bounded martingale difference inequality and Borel--Cantelli. This works for each pair of strategies and preserves finite-horizon expectations. The strategies can use the conditional rewards in their updates.

\subsection*{The difficulty with small discounts}

We write $\lambda$ for the weight on the current reward, so the continuation factor is $1-\lambda$. For a common weight $\lambda>0$ the discounted payoff is
\[
  \sum_{t\ge1}\lambda(1-\lambda)^{t-1}r_t .
\]
Consider the Big Match in the prediction formulation of \cite{HIN}. The minimizer chooses a bit, and the maximizer scores one for a correct simultaneous guess. Guessing one freezes that stage's score forever. At continuation value $1/2$, subtracting $1/2$ from the one-stage discounted game gives the matrix
\[
 \frac12\begin{pmatrix}\lambda&-\lambda\\-1&1\end{pmatrix},
\]
with rows and columns ordered $0,1$. The uniform column mix and a row mix guessing one with probability $\lambda/(1+\lambda)$ give centered value zero. Thus every discounted value, and so the limiting value, is $1/2$. Yet any stationary positive probability of guessing one loses in the long run against constant zero, and never guessing one loses against constant one. Tiny probabilities matter even when the numerical answer is simple.

In general the associated value operator contracts the maximum norm by $1-\lambda$. The maximum-norm algorithms of OpenAI \cite[\S\S8--9]{OAI} and Hajiaghayi and Mittal \cite[\S12]{HM} give polynomial time for simultaneous moves with ordinary binary discounts. The dependence on $\log(1/\lambda)$ matters. The quantitative reduction of Oliu-Barton \cite[Theorem~3]{OB} allows $\lambda=2^{-E}$ where $E$ can be exponential in the game size. Even writing the denominator of this discount can cost exponential time.

Asadi and Chatterjee \cite[Theorems~3.1--3.2]{AC} proved a TFNP upper bound for approximating limit-average, reachability and succinctly discounted values. Their verifier uses succinct strategies and bounds for the induced one-player problems. Their construction \cite[\S\S6.2--6.3]{AC} multiplies consecutive gaps between ordered values by increasing factors before truncation, producing a convex lower bound and a dual upper bound. We adapt these two bounds to control \emph{every} query of a deterministic search. A common cutoff at the smallest stopping scale avoids a separation estimate for the values. A quantitative form of the slope inequalities supplies a margin in each entry of a matrix game. Neither the ordering nor the strategies are known to that search.

\paragraph{Two uses of prices.}
We adapt the extremal price method of \cite[\S6]{OAI}. Think of a hypothetical lower bound $d_s$ on each value. Given a trial vector $x$, it suffices to identify the direction of the error at every state maximizing $d_s-x_s$ when the maximum is nonnegative. The search tolerates arbitrary answers elsewhere. Its implementation here has to handle demand strings with exponentially many possible binary positions. We count tuples of sparse strings by a carry automaton and solve small representative markets chosen by quantiles.

A second obstacle remains even if the state search is free. The matrix that must be tested at a trial vector can itself have entries with exponentially long binary expansions. The slopes in the rounding give a margin measured separately at each entry. We use another price search, this time on the logarithmic scales of action pairs. At a disputed pair it forces both players' hypothetical witnesses to put substantial scaled mass on that pair. This makes the margin visible to an ordinary linear program.

\paragraph{From values to play.}
We solve additional games in which one probability is confined to an interval. Bisecting on exponent and then significand gives both players' stationary strategies for positive stopping probabilities. For the safety player in a reachability game, the endpoint zero needs special care. We use a discount bound for the game with that endpoint already fixed. Finally we adapt the block method of Mertens and Neyman \cite[\S3]{MN}, \cite{MNshort}. The length of a block lets us use a discounted strategy whose error is much larger than the discount. We bound the cost of computing and sampling the next action at each stage. Hansen, Ibsen-Jensen and Neyman \cite{HIN} study the size of the memory and obtain uniform strategies with time-dependent updates and $O(\log T)$ public memory states through stage $T$ for fixed game and accuracy.

\begingroup
\small
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0pt}{1.5em}}
\makeatother
\setlength{\parskip}{3pt}
\tableofcontents
\endgroup
\clearpage

\section{Sparse prices and the sign of a matrix game}\label{sec:matrix}

Write $\bits(u)=\ceil{\log_2(u+1)}$ for nonnegative integers. All logarithms denoted by $\log$ have base two. A \emph{sparse rational} is specified by a list and a positive integer $q$, representing
\[
 q^{-1}\sum_{\nu=1}^h \sigma_\nu 2^{a_\nu},
 \qquad \sigma_\nu\in\{-1,1\},\quad a_\nu\in\mathbb Z .
\]
The exponents and $q$ are in ordinary binary. We call the case $q=1$ a sparse dyadic. We use the power-series representation of \cite[\S5.1]{AC}, allowing also positive exponents and an ordinary denominator. Every binary rational is a special case. A short integer coefficient on a term can always be expanded into its bits.

To compare two lists, clear the denominators, subtract and collect equal positions. Cancel opposite signs and replace like pairs by one term one position higher. Each replacement shortens the list. Once all positions are distinct the highest position determines the sign, since a finite sum of lower powers has smaller magnitude. Thus comparisons take polynomial time. Sums of polynomially many inputs and products of a constant number have polynomial descriptions by direct expansion. One can round bounded entries to any prescribed number of bits by binary search.

\subsection{The search guarantee}

Fix integers $a\le h$ and a budget $k\ge1$. An admissible demand is a string
\[
 d=\sum_{j=a}^h d_j2^j,\qquad d_j\in\{-1,0,1\},
 \qquad |\{j:d_j\ne0\}|\le k .
\]
Different strings with the same value are allowed. For $N$ coordinates use $2N$ \emph{slots} $s=(i,\sigma)$, $\sigma=\pm1$, and set $y_s=\sigma y_i$ for every vector, including a vector of signs.

A hypothesis assigns one admissible demand $d_s$ to each slot in a nonempty subset $S$. A query at $y$ returns $z\in\{-1,1\}^N$. The hypothesis is \emph{consistent} with a transcript if at each query
\begin{equation}\label{eq:cons}
 \max_{s\in S}(d_s-y_s)\ge0
 \quad\Longrightarrow\quad
 z_s=1\ \text{for every maximizing slot }s .
\end{equation}
In particular, a negative slot asks for a negative answer on its coordinate.

\begin{lemma}[Sparse price search]\label{lem:search}
There is a deterministic algorithm that returns $y$ satisfying $y_s\ge d_s$ on every slot of every consistent hypothesis. The number of queries and the bit cost outside the oracle are polynomial in $N,k$ and the bit lengths of $a,h$. Every queried or returned coordinate uses $O(Nk\log(2N))$ signed powers, none below position $a-1$, and has magnitude $O(N\log(2N)2^h)$.
\end{lemma}

Sections~\ref{sec:market} and~\ref{sec:implementation} prove the lemma. In particular its cost depends on the bit length of $h-a+1$. The lemma can be used even when the existence of a consistent hypothesis is conditional on the answer to a decision problem. We exploit this first for a matrix game.

\subsection{A test with an entrywise margin}

The logarithmic demands and reciprocal scalings in \cite[\S\S2--3]{OAI} make a large coordinate of a hypothetical witness detectable by a small linear program. There orthogonality excludes conflicting witnesses. Here the coordinates are action pairs, and a margin in a bilinear inequality will exclude a conflict even if the payoff at that pair is zero.

Write $\Delta_m$ for the probability simplex on $m$ elements. Let $A$ be an $m\times n$ matrix of sparse rationals, and let $G$ be a matrix of powers $G_{ij}=2^{w_{ij}}$, with binary integer exponents, such that $|A_{ij}|\le G_{ij}$. Let $0<\rho<1/4$ be an ordinary binary dyadic.

\begin{lemma}[Matrix test]\label{lem:test}
A deterministic polynomial-time algorithm returns a sign, required to be positive in case \textup{(P)} and negative in case \textup{(Q)}, where
\begin{align*}
 \textup{(P)}&\quad \exists p\in\Delta_m\quad p^\top(A-2\rho G)\ge0,\\
 \textup{(Q)}&\quad \exists q\in\Delta_n\quad (A+2\rho G)q\le0 .
\end{align*}
The inequalities are componentwise. Either answer is allowed outside these two cases.
\end{lemma}

\begin{proof}
The cases are disjoint by evaluating against the opposite witness and using $p^\top Gq>0$. We want a search in which a row witness forces one whole row of final prices to be positive, and a column witness forces one whole column to be negative. For this purpose we use one coordinate per action pair.

\paragraph{Trimming the witnesses.}
Set $W=\max(1,\max_{ij}|w_{ij}|)$, $J=\ceil{\log(1/\rho)}$ and
\[
 K=2W+J+\ceil{\log(m+n)}+4 .
\]
In (P) set entries of $p$ smaller than $2^{-K}$ to zero. Without renormalizing, the remaining nonzero vector satisfies $p^\top(A-\rho G)\ge0$. Indeed the slack before deletion is at least $\rho 2^{-W}$ per column and the loss is at most $2m2^{W-K}$. The same argument in (Q) gives a nonzero $q$ with $(A+\rho G)q\le0$. We use $p,q$ for the trimmed vectors.

\paragraph{Demands.}
Put $C=K+W+2$. In (P) take the positive slots in every retained row, with demands
\[
 C+\floor{\log p_i}+w_{ij}.
\]
In (Q) take the negative slots in every retained column, with demands $C+\floor{\log q_j}$. All are positive integers at most $C+W$. Use Lemma~\ref{lem:search} with $a=0$, $h=\bits(C+W)$ and $k=h+1$. The query coordinates are half-integers of polynomial bit length. The oracle needs neither witness.

\paragraph{Rescaling a query.}
For query $y$ put $\tau_{ij}=\floor{y_{ij}}$ and define
\[
 P_i=2^{\min_j(\tau_{ij}-w_{ij})},\qquad
 Q_j=2^{-\max_i\tau_{ij}},\qquad
 L_{ij}=P_iG_{ij}2^{-\tau_{ij}},\qquad
 R_{ij}=Q_j2^{\tau_{ij}}.
\]
Every row of $L$ and every column of $R$ has maximum one, and
$L_{ij}R_{ij}=P_i Q_j G_{ij}$. In (P) set
$u_i=(p_i/P_i)/\max_h(p_h/P_h)$. In (Q) set
$v_j=(q_j/Q_j)/\max_l(q_l/Q_l)$. At every maximizing slot of the respective hypothesis,
\begin{equation}\label{eq:visible}
 \text{(P)}\quad u_i,L_{ij}\ge1/4,\qquad
 \text{(Q)}\quad v_j,R_{ij}\ge1/4 .
\end{equation}
In fact, the positive surplus minus $C$ differs from
$\log(p_iG_{ij}2^{-\tau_{ij}})$ by a number in $(-2,0]$. Its maximizer attains at least a quarter of the largest product. Dividing by that largest product gives $u_iL_{ij}$, whose factors are at most one. On the negative side the surplus minus $C$ differs from $\log(q_j2^{\tau_{ij}})$ by a number in $(-1,1)$, giving the claim for $v_jR_{ij}$.

\paragraph{Answering with short data.}
Form approximations $\widehat B_{ij}$ to
\[
 B_{ij}=P_i Q_j(A_{ij}-\rho G_{ij}),\qquad |B_{ij}|\le1+\rho ,
\]
with error at most $\xi$, the largest power of two at most $\rho/(2048mn)$. This takes only exponent shifts and sparse comparisons on a binary search in $[-2,2]$. Give coordinate $(i,j)$ a positive sign exactly when $L_{ij}\ge1/4$ and the ordinary linear program
\begin{equation}\label{eq:testLP}
  0\le u\le\one,\qquad u_i\ge 1/4,\qquad
  u^\top\widehat B\ge -m\xi\one^\top
\end{equation}
is feasible.

At a maximizing positive slot the normalized witness satisfies $u^\top B\ge0$, so the test passes. Suppose it also passed at a maximizing negative slot in case (Q). Take any feasible $u$ in \eqref{eq:testLP} and the normalized $v$ from (Q). Rounding and feasibility give the first inequality in the following chain. The trimmed column inequality gives the second.
\[
 -2mn\xi\ \le\ u^\top Bv
 \ \le\ -2\rho\sum_{h,l}u_hv_l L_{hl}R_{hl}
 \ \le\ -2\rho/4^4 .
\]
The last step uses just the pair $(i,j)$, by \eqref{eq:visible} and the two tests. This is impossible. Thus all required labels are correct, even at ties.

In (P) the returned prices have a strictly positive row. In (Q) they have a strictly negative column. The two cannot coexist, so we return positive exactly when there is a strictly positive row. The only large powers used numerically were encoded by their exponents, and the programs \eqref{eq:testLP} have ordinary polynomial bit size.
\end{proof}

\section{Discounted games with sparse data}\label{sec:stop}

It is useful to allow a separate stopping probability for each action pair. A row of the outcome table consists of a win probability $a_{sij}$, a loss probability $c_{sij}$ and continuation probabilities $Q_{sij,t}$, nonnegative and summing to one. Assume
\[
 \lambda_{sij}=a_{sij}+c_{sij}>0,\qquad
 \lambda_*=\min_{sij}\lambda_{sij}.
\]
The payoff is the indicator of a win. For instance $a=\lambda r$, $c=\lambda(1-r)$, $Q=(1-\lambda)P$ realizes normalized discounting in expectation. Equivalently the current expected payment is $a$ and the continuation vector is multiplied by $Q$. Independent stopping coins can be integrated out since, conditional on continuing, play has the given transition law.

\begin{theorem}[Positive stopping]\label{thm:stop}
With an explicit table of sparse rationals, the values can be computed to additive error $2^{-b}$ in time polynomial in the sparse input length and $b$. In particular, for ordinary game data of length $L$ and common current weight $2^{-E}$, $E\ge1$, the time is $\poly(L,b,\log(E+1))$.
\end{theorem}

Let $V$ be the fixed point of the operator with coordinate
$\val [a_{sij}+\sum_t Q_{sij,t}x_t]_{ij}$, where $\val$ denotes matrix-game value. The operator preserves $[0,1]^n$ and contracts the maximum norm by at most $1-\lambda_*$. Optimal mixes in the matrices at $V$ give stationary optimal strategies from every state. Indeed, iterate their one-stage inequalities with continuation $V$ for $T$ moves. The remaining tail has magnitude at most $(1-\lambda_*)^T$. We use the centered matrices
\begin{equation}\label{eq:matrix}
 A_s(x)_{ij}=a_{sij}-\lambda_{sij}x_s+\sum_t Q_{sij,t}(x_t-x_s),
 \qquad \val A_s(V)=0 .
\end{equation}

\subsection{Two sparse bounds on the value vector}

Fix $F\ge1$ with $\Lambda=2^{-F}\le\lambda_*$. It is easy to find such an $F$ in binary. After clearing the short denominators each positive entry is at least the smallest power on its list divided by its denominator. Take
\[
 e=2^{-(b+3)},\qquad K=b+9+\ceil{\log n},\qquad
 g=2^{-K},\qquad \rho=g/32.
\]
In particular $ng\le e/64$. We construct a vector $\ell$ slightly below $V$. Moving all coordinates down by $e$ alone would give slack only of order $\lambda_{sij}e$. We also want slack on the scale of the differences being averaged. Following the increasing-factor construction of \cite[\S6.3]{AC}, we give the consecutive gaps increasing slopes, with the slope used at a state strictly between its two neighboring slopes.

Here the base is shifted down while the target slopes exceed one. We stop refining the mesh when gaps are below $\Lambda$. This may spoil exact convexity by a controlled additive error that the downward shift absorbs. The construction works for $V\in[-1,1]^n$ and $|a_{sij}|\le\lambda_{sij}$, so we can use it again after exchanging the players and negating the payoff. Order the states for the proof so that $V_1\le\cdots\le V_n$, breaking ties arbitrarily. Write $D_j=V_{j+1}-V_j$. Set
\[
 \ell_1=(g/4)\floor{4V_1/g}-e .
\]
For $D_j>0$ put
\begin{equation}\label{eq:gaps}
 h_j=K+2+\min\{F,\ceil{\log(1/D_j)}\},\qquad
 \ell_{j+1}-\ell_j=2^{-h_j}\floor{2^{h_j}(1+4jg)D_j}.
\end{equation}
Use zero increment when $D_j=0$. The loss per increment is at most
$(g/4)(D_j+\Lambda)$, and $D_j2^{h_j}\le2^{K+3}$. Thus each significand needs at most $K+6$ bits. The total absolute mass of the terms before collecting is less than eight, since the unshifted base has magnitude at most $1+g/4$ and the increments sum to at most $2(1+4ng)$. Collection only reduces the number and absolute mass of terms. Consequently the coordinates are admissible demands with
\begin{equation}\label{eq:alphabet}
 a=-(K+2+F),\qquad h=3,\qquad k=(n+3)(K+8).
\end{equation}

With $\alpha_s=1+(4s-2)g$ we claim that
\begin{align}
 e/2&\le V_s-\ell_s\le2e,\label{eq:slack}\\
 \ell_t-\ell_s&\ge\alpha_s(V_t-V_s)+g|V_t-V_s|-ng\Lambda/4 .
 \label{eq:bow}
\end{align}
Indeed the upward change from the slopes is at most $8ng$, and the total downward rounding loss is at most $(g/4)(1+2+n\Lambda)$. This gives \eqref{eq:slack}. For $t>s$, each slope is at least $\alpha_s+2g$, and the losses total at most $(g/4)(V_t-V_s+n\Lambda)$. For $t<s$, each intervening slope is at most $\alpha_s-2g$ and rounding down helps when the difference is reversed. This proves \eqref{eq:bow} including tied states.

\subsection{A label at every largest shortfall}

At any query $x$, for each state $s$ round $|A_s(x)_{ij}|+\lambda_{sij}$ up to a power of two $G_{ij}$, keeping powers unchanged. Use Lemma~\ref{lem:test} on $A_s(x),G,\rho$ for the sign at $s$. This uses only the query and the game.

Suppose $s$ maximizes $\ell_i-x_i$ and the maximum is nonnegative. Then $x_s\le\ell_s$ and $x_t-x_s\ge\ell_t-\ell_s$ for all $t$. Fix an action pair and abbreviate
\[
 A=A_s(x)_{ij},\quad B=A_s(V)_{ij},\quad
 \lambda=\lambda_{sij},\quad Z=\sum_t Q_{sij,t}|V_t-V_s|.
\]
Using \eqref{eq:slack}--\eqref{eq:bow}, $|a_{sij}-\lambda V_s|\le2\lambda$ and $1\le\alpha_s\le1+4ng$ gives
\begin{align*}
 H:=A-\alpha_s B
 &\ge \lambda(e/2-8ng)+gZ-ng\Lambda/4\\
 &\ge g(Z+\lambda).
\end{align*}
The first inequality uses $\sum_t Q_{sij,t}\le1$, and the second uses $\Lambda\le\lambda$. Since $|B|\le Z+2\lambda$ and $\alpha_s\le2$,
\[
 |A|+\lambda\le H+2Z+5\lambda\le 6H/g .
\]
Thus $H\ge (g/12)G_{ij}\ge2\rho G_{ij}$. Crucially, $\alpha_s$ is the same for the whole matrix. A maximizing optimal mix in $A_s(V)$ now witnesses (P), forcing a positive sign.

For the opposite bound apply the same construction to $-V$ with the players exchanged and the payment negated. Denote the lower vector so obtained by $\ell'$. The matrix at $-x$ becomes $-A_s(x)^\top$ and the scale matrix becomes $G^\top$. A nonnegative maximum of $\ell'_i+x_i$ therefore forces (Q) at every maximizer in the original game. The behavior of the test outside the two cases is immaterial.

\begin{proof}[Proof of Theorem~\ref{thm:stop}]
Run Lemma~\ref{lem:search} on the states with \eqref{eq:alphabet} and the labels just described. The positive slots with demands $\ell_i$ and the negative slots with demands $\ell'_i$ give two consistent hypotheses. Hence the result $y$ satisfies
\[
 V_i-2e\le\ell_i\le y_i\le-\ell'_i\le V_i+2e.
\]
Rounding to mesh $2^{-(b+2)}$ and clipping to $[0,1]$ suffices.

The outer queries have polynomial sparse descriptions and magnitude $O(n\log(2n))$. Formula~\eqref{eq:matrix} uses only sums and a bounded number of product layers. The scale exponent is found by binary search using sparse comparisons, with lower endpoint $-F$ and an upper endpoint from $|A|\le 1+2\norm{x}$. This works also at exact cancellation. The inner search in Lemma~\ref{lem:test} uses ordinary half-integers of polynomial bit length. Both searches have polynomial cost, and their nesting depth is two. In particular $1-2^{-E}$ is used as a two-term list throughout.
\end{proof}

\section{Passing to limits and parity}\label{sec:limits}

For a map $\chi$ from the states onto $[d]$, let $V(\lambda_1,\ldots,\lambda_d)$ use current weight $\lambda_{\chi(s)}$ at state $s$. Consider the ordered limit
\begin{equation}\label{eq:limits}
 v^\chi=\lim_{\lambda_1\downarrow0}\cdots\lim_{\lambda_d\downarrow0}
                 V(\lambda_1,\ldots,\lambda_d) .
\end{equation}
The innermost limit is taken first. Asadi, Chatterjee, Saona and Svoboda \cite[Theorem~18]{ACSS} give a quantitative reduction to state-dependent discounts, extending the one-parameter estimate of \cite{OB}. Asadi and Chatterjee \cite[\S9]{AC} explain its use for TFNP certificates for parity. We give the bit bound here via the determinant game of Attia and Oliu-Barton \cite{AO} and its multivariate version in \cite{ACSS}. Tracking all feasibility minors gives a short proof covering ties and sparse table entries. We will also use the dependence on precision in Section~\ref{sec:online}.

\begin{lemma}[Separated discounts]\label{lem:discounts}
Let $m$ bound both action counts at every state, $D=m^n$, and let a common denominator $N$ for the rewards and transitions satisfy $N\le 2^B$. For $r\ge1$ put
\[
 U(r)=(D+2)\bigl[r+n(B+3+\bits(n))+\bits(D+2)+4\bigr].
\]
Then \eqref{eq:limits} exists and
$\norm{V(\lambda_1,\ldots,\lambda_d)-v^\chi}\le 2^{-r}$ whenever
\[
 0<\lambda_1\le 2^{-U(r)},\qquad
 0<\lambda_{i+1}\le\lambda_i^{n(D+2)+1}\quad(1\le i<d).
\]
\end{lemma}

\begin{proof}
For positive weights in $(0,1]$ the graph of $V$ is semialgebraic. The fixed point equations can be expressed by the existence of row and column distributions satisfying the two one-stage inequalities at every state. A bounded semialgebraic function of one variable has a one-sided limit, and the graph obtained by taking a limit with parameters is again semialgebraic by real quantifier elimination. This gives existence successively. We now bound the error without running elimination.

\paragraph{A matrix for each comparison.}
Fix a starting state $s$ and a threshold $z$ on the mesh $2^{-r}$ in $[0,1]$. Index a matrix by the pure stationary policies of the two players, at most $D$ on each side. At a policy pair let $Q$ and $a$ denote its continuation matrix and win vector as in Section~\ref{sec:stop}. Put $M=I-Q$ and let $M_s$ replace column $s$ of $M$ by $a$. The entry of the comparison matrix is
\[
 W=N^n2^r(\det M_s-z\det M).
\]
Here $\det M>0$, since $I-tQ$ is nonsingular for $0\le t\le1$ and the determinant starts at one. By Cramer's rule the sign compares the payoff under the pair with $z$.

In fact $\val W$ has the sign of $V_s-z$. Sample the maximizing stationary optimum independently at each state to obtain a distribution on pure policies. Against any fixed pure policy, taking expectations replaces each determinant row by its mixture by multilinearity and independence. For the resulting stationary pair the payoff is at least $V_s$. If $V_s>z$ this gives a strictly positive expected entry against each column, and for $V_s=z$ a nonnegative one. The minimizing optimum gives the reverse bounds. This use of the policy matrix is solely for analysis.

\paragraph{Stable signs.}
Each entry of $W$ is an integer polynomial in the current weights, of individual degrees at most $n$ and coefficient absolute sum at most
\[
 C=2^{r+1}n!(3N)^n .
\]
Indeed each entry of $NM$ or of the scaled replacement column has coefficient absolute sum at most $3N$. The two feasibility systems
\[
 p\in\Delta,\quad p^\top W\ge0,\qquad\text{and}\qquad
 q\in\Delta,\quad Wq\le0
\]
decide the sign, including zero. Feasibility is determined by signs of minors of order at most $D+1$ of the constraint arrays augmented by their right hand sides. A nonempty feasible set has a vertex by compactness, and each candidate basis and all its constraint residuals can be tested by Cramer's rule. Thus all relevant polynomials have individual degrees at most $R=n(D+2)$ and coefficient absolute sum at most $(D+2)!\, C^{D+2}<2^{U(r)}$.

Order monomials lexicographically on the exponent tuple read from $\lambda_d$ back to $\lambda_1$, least first. Each monomial after the first nonzero term has size at most $\lambda_1$ times that first monomial. Indeed, if the last differing index is $j$, the ratio is at most
\[
 \lambda_j\prod_{i<j}\lambda_i^{-R}\le\lambda_1
\]
by successive use of $\lambda_{i+1}\le\lambda_i^{R+1}$. The leading integer coefficient therefore fixes the sign throughout the indicated region. Identically zero minors stay zero. All comparisons on the mesh are constant there. Taking the limits in the prescribed order keeps the value in the same closed mesh interval, proving the estimate.
\end{proof}

\begin{corollary}\label{cor:limits}
For rewards in $[0,1]$ the ordered limit and all three vectors in Theorem~\ref{thm:main} can be approximated in polynomial time even for sparse rational tables.
\end{corollary}
\begin{proof}
Take $r=b+1$ and use $\lambda_i=2^{-U(r)(n(D+2)+1)^{i-1}}$. The exponents have polynomial bit length since $d\le n$. For sparse input, take as common denominator the product of the ordinary list denominators times $2^f$, where $f$ is the maximum of zero and the negatives of all positions used. Thus we may take $B=f+\sum_q\bits(q)$ without constructing $N$. Theorem~\ref{thm:stop} supplies the other $2^{-r}$ of error.

For $d=1$ the limit is $v$ by \cite{MN}. For reachability make targets absorbing with reward one and pay zero elsewhere. For parity, order the distinct priorities increasingly, set $\chi$ equal to the rank, and pay one for an even original priority and zero for an odd one. The limit in \eqref{eq:limits} is the parity value by de Alfaro, Henzinger and Majumdar \cite[Theorem~4]{DHM}. To match conventions, their winning condition uses the \emph{largest} recurrent color. Replace priority $p$ by $C_0-p$ for an even $C_0$ at least the maximum priority, omitting unused colors. Their continuation weight is $1-\lambda_{\chi(s)}$, and the lowest color is sent to continuation one first. For positive stopping weights their nested fixed points give exactly the state-dependent equation here. At the successive fixed points each bound variable equals the value of the common body, and the resulting equation has a unique solution by contraction.
For the complementary event one can exchange players and increase every color by one. This keeps the ordering and complements the discounted reward, giving the minimizing guarantee from the same theorem.

The strategies in \cite{DHM} observe state histories. For a state objective, the guarantees in that model carry over to public actions. Fix a strategy using only the state history. Against it, replace any full-history opponent by the conditional distribution of its next move given the state history. The fixed player's fresh random move is independent of that move given the state history, so the state process has the same law by induction. Applying this to both players proves the corollary and Theorem~\ref{thm:main}.
\end{proof}

In particular, taking the product with an explicitly given deterministic parity automaton gives the same polynomial bound in the combined input size for the accepted event. The automaton state is computable from the public history.

\section{Computing stationary strategies}\label{sec:stationary}

\begin{theorem}\label{thm:stationary}
In the sparse input model, one can compute stationary $2^{-b}$-optimal strategies for both players in positive-stopping games and in reachability games, in polynomial bit time. The output probabilities are sparse dyadics summing exactly to one at each state.
\end{theorem}

A typical self-reduction would fix a move by deleting inferior alternatives. A mixed action requires a continuum of alternatives, and searching by absolute accuracy alone may cost exponentially many steps. We use a single interval constraint, a search on exponents, and a direct comparison of return probabilities. We first explain which games have to be queried.

\subsection{Restricting one player}

In positive-stopping games we can work on either player, always leaving the opponent unrestricted. In reachability we compute the maximizing strategy by making the targets absorbing, using their indicators as rewards, and choosing a common current weight from Lemma~\ref{lem:discounts} for error $2^{-(b+1)}$. Every discounted payoff is bounded above by the reachability indicator pathwise. Thus a stationary maximizing strategy within $2^{-(b+1)}$ for that discount suffices.

For the minimizing player we work directly with reachability. We recall the relevant facts, also for games obtained by restricting the actions. With targets fixed at one, iterate the reachability operator (take the matrix value of the expected next vector) from zero off target. The increasing limit $w$ is a fixed point by continuity and is guaranteed up to arbitrary error by finite-horizon play. A minimizing mix at $w$ in each state makes the stopped process of $w$-values a supermartingale, bounding every hitting probability by $w$ from above. Thus $w$ is the value and one stationary minimizer works from all states. With this player fixed, the maximizing best-response value is the supremum over stationary responses. Indeed discounted values for absorbing targets tend to the hitting value, and their stationary maximizers guarantee at least their discounted payoffs for hitting.

At each state we progressively fix probabilities of the player being constructed. If the fixed probabilities leave mass $R>0$ on at least two free actions, select one and impose an interval $[l,u]\subseteq[0,R]$ on its probability $p$. This polytope is the convex hull of distributions that use one endpoint for $p$ and put all remaining free mass on a single other action. To see this, keep the conditional distribution on the other actions fixed while interpolating the two endpoints, then decompose that distribution. Thus the restriction costs at most twice the original action count. Replace each of these distributions by one action with its averaged outcome row. The one-stage operators agree, proving the claimed value interpretation also under public monitoring. A stationary mix of these new actions is implemented by its average distribution on original actions. The one-stage guarantees and the response against a fixed stationary strategy depend only on that distribution.

When an interval is split into two closed subintervals covering it, at least one child has the entire parent value vector. A stationary optimum valid from every state lies in that child. Both child vectors move only in the unfavorable direction by restriction. Query the two vectors to maximum error $\zeta$ and keep the child with the better estimated sum of values, using the appropriate direction. Its loss in any coordinate is at most $2n\zeta$, since this bounds the sum of the nonnegative losses.

\subsection{How fine an interval suffices?}

Suppose a stationary policy is changed at just one state and each action probability there changes by a factor between $1-\theta$ and $1+\theta$, keeping zeros, where $0<\theta\le1/2$. Against any stationary opponent the win or hitting probability changes by at most $4\theta$ at every state. For a proof, start at the changed state and stop the excursion on a win, loss or first return. In reachability, count an infinite excursion without a hit as a loss. The win and loss probabilities $w,l$ of this excursion are nonnegative linear functions of the distribution at its start. The eventual success probability is $w/(w+l)$, with value zero when $w+l=0$. Each of $w$ and $w+l$ changes by a factor in the stated interval, giving the bound. From other states first condition on reaching the changed state before termination. Since the opponent can attain or approach the best response by stationary play, the same bound holds for the guaranteed payoff.

Split first at $R/2$. On the selected half use the smaller mass $x$, either $p$ or $R-p$, as coordinate. If $0<l\le x\le u\le R/2$ and $u-l\le\theta l$, fix $x=l$. Rescale the other free probabilities proportionally to maintain the total. Both $x$ and $R-x$ change by relative error at most $\theta$, so applying this operation to a stationary optimum loses at most $4\theta$. No knowledge of that optimum is required to fix $p$.

It remains to justify setting $x=0$ when $0\le x\le t_0$ for a chosen small $t_0$. Moving this mass costs at most $t_0$ in total variation. For positive stopping, the two operators for the interval and the endpoint differ by at most $t_0$ on the unit cube. Each allowed distribution can be moved to the endpoint by transferring at most that much mass, in either half of the original interval. Contraction bounds the value change by $t_0/\lambda_*$.

For reachability the contraction argument needs a different order of operations. For example, if on every visit to a state one action reaches the target and the other returns, any fixed positive probability of the first action gives eventual success one, and probability zero gives zero. To treat the minimizing player, fix the endpoint game $G_0$ first. Choose $\lambda=2^{-U(r)}$ for its absorbing-target discount approximation to error $\eta=2^{-r}$, by Lemma~\ref{lem:discounts}. Write $G_I$ for the game with the interval $I=[0,t_0]$ in the smaller mass, truncated at $R/2$ if needed. Denote reachability and discounted values by $w$ and $V_\lambda$. Componentwise,
\begin{equation}\label{eq:zero}
 w(G_0)\le V_\lambda(G_0)+\eta\one
 \le V_\lambda(G_I)+(\eta+t_0/\lambda)\one
 \le w(G_I)+(\eta+t_0/\lambda)\one .
\end{equation}
The middle inequality uses the variation bound for a fixed discount. Only the endpoint game needs a convergence estimate, so its exponent is independent of $t_0$. In both models the loss is at most $2\eta$ by taking $t_0=\eta 2^{-F}$, where $F$ bounds the stopping exponent as in Section~\ref{sec:stop} or equals $U(r)$ for $G_0$, respectively. Either possible endpoint can be handled after the first split.

\subsection{The search and its bit cost}

\begin{proof}[Proof of Theorem~\ref{thm:stationary}]
Let $A_0$ be the total number of original actions of the selected player over all states. Take $\eta=2^{-r}\le 2^{-b}/(8A_0)$ with the smallest such $r$. For each new probability, precompute a common upper bound $F$ for the two possible endpoints before splitting, using the larger of their bounds in \eqref{eq:zero}. In positive stopping the original $F$ works for all restrictions.

After the first split use the sorted breakpoints $0$, all powers $2^{-j}$ with $0\le j\le F+r$ strictly below $R/2$, and $R/2$. Binary search by index, using the two-child comparison at each split, until the interval is between consecutive breakpoints. The range of $j$ is obtained by sparse comparisons. If the left endpoint is zero, apply the preceding endpoint estimate. Otherwise the ratio of endpoints is at most two. With $r$ further ordinary bisections the width is at most $\eta$ times the lower endpoint. Fix the smaller mass as above. There are at most
\[
 T_0=3+\ceil{\log(F+r+3)}+r
\]
splits for this probability. Take dyadic oracle error $\zeta$ just below or equal to $\eta/(2nT_0)$. Splitting and fixing together lose at most $5\eta$ in each coordinate. Repeat until the last probability is forced in each state, assigning zeros if the remaining mass vanishes. The loss telescopes through at most $A_0$ fixings. At the end the selected player has just one distribution per state, with the asserted guarantee. For the reaching player use the extra precision bit specified at the start of the section.

We detail why successive restrictions remain short. Rebuild each queried table from the original rows. At each fixing, all interval endpoints used are linear combinations of $R$ and at most two new powers, with dyadic coefficients of $O(r+1)$ bits. The same holds for the new remaining mass. Store one coefficient for each introduced power, collecting the coefficient of the old $R$ before expanding it. Thus only $O(A_0)$ powers per state are needed, with coefficient lengths $O(A_0(r+1))$, which can finally be expanded into signed bits.

For reachability let $f$ bound the depths of the binary positions in probabilities fixed so far, so their denominators divide $2^f$. If $B_0$ bounds the logarithm of an original common denominator then $B_0+f$ works for either endpoint game, since its extra probabilities are fixed masses and their remainder. The action count is at most $2m$ per state. The next depth is at most $\max(f,F+r)+O(r+1)$, where $F$ is bounded by the expression in Lemma~\ref{lem:discounts} with $B=B_0+f$ and $D=(2m)^n$. This expression is affine in $f$ with coefficients of polynomial bit length. Iterating it $A_0$ times adds only polynomially many bits to the depth. Hence the sparse table sizes, numbers of splits and requested precisions are polynomial throughout.
\end{proof}

This proves Theorem~\ref{thm:strat}(i). The stationary strategies here may have doubly exponentially small positive probabilities, consistent with the lower bounds in \cite{CHI}.

\section{Playing the average-reward game online}\label{sec:online}

We prove Theorem~\ref{thm:strat}(ii). Solan and Vieille \cite{SV} gave a computable construction of uniformly near-optimal strategies using leading terms of Puiseux expansions. They explain the difficulty of bounding the running time for the leading coefficients. We use the adaptive blocks of Mertens and Neyman \cite[\S3]{MN}, who already allow discounted strategies with error proportional to the length of the block times the current weight. Our schedule makes this tolerance accessible to the polynomial-time solver. It uses only the convergence rate for values. In a single stage the current reward has coefficient $\lambda$, so an error much larger than $\lambda$ could overwhelm it. In a block of length $L$ the coefficient of the average is approximately $\lambda L$. We arrange that $\lambda L=s^{-2}$ for a counter $s$ which moves by at most two per block. This choice makes $-1/s$ the correction to the value in a bounded submartingale.

In this section $L(s)$ denotes a block length, and we use the ordinary binary representation of the game. Write $\delta=2^{-b-5}$, $d_0=b+5$, and compute $\widehat v\in[0,1]^n$ with $\norm{\widehat v-v}\le\delta$ by Theorem~\ref{thm:main}. We construct the maximizing strategy. Apply the same construction with reward $1-r$ and the roles exchanged for the minimizing strategy.

\subsection{A schedule with short descriptions}

Use $U$ and $D$ from Lemma~\ref{lem:discounts} for a single current weight. Put
\[
 A=U(d_0+6),\qquad p=2(D+2),\qquad M=128p/\delta .
\]
The counter starts at $M$ and takes values in $\delta\mathbb Z$ above or equal to $M$. For real $s\ge M$ let
\begin{equation}\label{eq:schedule}
 \begin{aligned}
 k&=\floor{\log s},\qquad u=p(s2^{-k}-1),\qquad j=\floor{u},\\
 L(s)&=2^{A+pk+j}(1+u-j),\qquad
 \gamma=s^{-2},\qquad \lambda(s)=\gamma/L(s).
 \end{aligned}
\end{equation}
Thus $L$ interpolates successive powers of two linearly, with $p$ pieces on $[2^k,2^{k+1}]$. The pieces meet continuously, including at the ends of these intervals. On the counter grid $L(s)$ is integral since the denominator in $1+u-j$ divides $2^{k+d_0}$ and $A+pk\ge k+d_0$. Its significand and binary exponent, as well as the sparse rational $\lambda(s)$, have descriptions of length polynomial in the game size, $b$ and $\log s$. In particular the reciprocal of the significand needs only an ordinary denominator.

Two properties of the schedule will be used. First, since $A+pk=U(d_0+6+2k)$,
\begin{equation}\label{eq:onlineprecision}
 \norm{V(\lambda(s))-v}\le 2^{-d_0-6-2k}\le\delta\gamma/16 .
\end{equation}
Second, the logarithmic derivative $L'/L$ where defined is at most $p2^{-k}\le2p/s$. It follows by integration that
\begin{equation}\label{eq:length}
 |L(y)-L(s)|\le(\delta/4)L(s)\qquad
 (s,y\ge M,\ |y-s|\le2),
\end{equation}
since the change in $\ln L$ is at most $4p/M$. For fixed game and accuracy the relative change tends to zero as $s\to\infty$.

\subsection{One block}

At the start of the block compute a stationary maximizing policy for discount $\lambda(s)$ by Theorem~\ref{thm:stationary}, with error at most $\delta\gamma/16$ (precision $d_0+6+2k$ suffices). Use it throughout the block. For now use its exact sparse probabilities. Let $X,X'$ be the states at the beginning of this block and the next, and let $a$ be the block average. Update
\[
 d=\delta\floor{(a-\widehat v_{X'}+4\delta)/\delta},
 \qquad s'=\max(M,s+d).
\]
Then $a-v_{X'}+2\delta\le d\le a-v_{X'}+5\delta$ and $|s'-s|\le2$.

Condition throughout on the public past at block start. Let $w$ be the vector guaranteed by the fixed policy in the discounted game. Its distance from $v$ is at most $\delta\gamma/8$ by \eqref{eq:onlineprecision}. Its one-player fixed point inequality, iterated for $l=L(s)$ stages against any opponent, gives
\[
 \E\left[\sum_{i=0}^{l-1}\lambda(1-\lambda)^i r_{i+1}
                  +(1-\lambda)^l w_{X'}\right]\ge w_X ,
\]
where the stage indices are local to this block. Replacing $w$ by $v$ costs at most $\delta\gamma/4$. Replacing the weights by $\lambda$ on every reward and $1-\gamma$ on the continuation costs at most $\gamma^2$, since
$\sum_{i<l}\lambda(1-(1-\lambda)^i)\le\gamma^2/2$ and the continuation changes by that same sum. Consequently
\begin{equation}\label{eq:block}
 \E[v_{X'}-v_X+\gamma(a-v_{X'})]\ge-\delta\gamma/2 .
\end{equation}
The lower bound on $s$ ensures $\gamma\le\delta/4$.

For $\Delta=s'-s$ we have the exact identity
\[
 -1/s'+1/s=\gamma\Delta-\gamma\Delta^2/s'
 \ \ge\ \gamma d-4\gamma/M .
\]
Combining this with \eqref{eq:block} yields
\begin{equation}\label{eq:drift}
 \E[v_{X'}-1/s']\ge v_X-1/s+\delta\gamma .
\end{equation}
Index the blocks by $i\ge0$, with starting state $X_i$ and counter $s_i$. The bounded submartingale $v_{X_i}-1/s_i$ converges almost surely, and summing the drift gives
\[
 \E\sum_{i\ge0}s_i^{-2}\le 2/\delta .
\]
Thus $s_i\to\infty$ almost surely, and $v_{X_i}$ converges to a random variable $Z$ with $\E Z\ge v_{X_0}-1/M$. The number $N_M$ of blocks starting with $s_i\le M+2$ has expectation at most $2(M+2)^2/\delta$.

\subsection{From blocks to stages}

The next estimates account for the different lengths of the blocks, which depend on past rewards. Set $\Phi(s)=\int_M^s L(y)\,dy$. By \eqref{eq:length},
\[
 L(s)(s'-s)\ge\Phi(s')-\Phi(s)-\delta L(s).
\]
Only when $s\le M+2$ can clipping at $M$ increase the step, and then by at most two. Therefore, writing $l_i=L(s_i)$ and $a_i$ for block averages, summing from the initial $M$ over any number of completed blocks gives
\begin{equation}\label{eq:det}
 \sum_{i<k} l_i a_i\ge
 \sum_{i<k} l_i(v_{X_{i+1}}-6\delta)-2L(M+2)N_M .
\end{equation}
Here $\Phi(s_k)\ge0$ and the bound is pathwise.

For $T\ge1$ let $J(t)$ index the block containing stage $t$, and put $k=J(T)$. The length $l_k$ bounds the loss from using the end value of this block for its unfinished portion. By \eqref{eq:length} and telescoping,
\[
 l_k\le L(M)+(\delta/4)\sum_{i<k} l_i\le L(M)+\delta T .
\]
As rewards are nonnegative and values at most one, \eqref{eq:det} gives
\begin{equation}\label{eq:horizon}
 \bar r_T\ge \frac1T\sum_{t=1}^T v_{X_{J(t)+1}}-7\delta
                 -\frac{L(M)+2L(M+2)N_M}{T}.
\end{equation}
Almost surely the Ces\`aro mean on the right converges to $Z$, since each block is finite. The last numerator is almost surely finite. This proves the lower-limit guarantee with loss $7\delta+1/M$ in expectation.

For the uniform guarantee, $J(t)+1$ is a bounded stopping time for the filtration at block boundaries. Indeed one knows by the start of block $i$ whether the preceding blocks cover $t$, and $J(t)+1\le t$. Optional sampling in \eqref{eq:drift} gives $\E v_{X_{J(t)+1}}\ge v_{X_0}-1/M$. Hence the loss in expected average is at most $9\delta$ whenever
\[
 T\ge T_*=\delta^{-1}\bigl[L(M)+4L(M+2)(M+2)^2/\delta\bigr].
\]
A binary upper bound $H$ on $\log T_*$ follows from the two exponents and short significands in \eqref{eq:schedule}, by rounding each factor up to a power of two and allowing a further bit for addition.

\subsection{Implementation and sampling}

At stage $t$ the counter is at most $M+2t$. We compare the within-block count to the sparse length, and only need the ordinary expansion of a block length once that block has elapsed. Sums of observed rewards use a common denominator of polynomial bit length in the original game and a numerator of $O(\log(t+1))$ additional bits. Thus computing the policy, the counter update and all needed precision parameters takes polynomial time in the original input size, $b$ and $\log(t+1)$.

To implement play with worst-case time bounds, round cumulative action probabilities down to a mesh $2^{-h_t}$ with $m2^{-h_t}\le\delta/(t+1)^2$, taking the smallest such nonnegative $h_t$. This keeps the last cumulative probability equal to one and uses $h_t=O(b+\log m+\log(t+1))$ fair bits. Sparse comparisons suffice. The change in total variation is at most $m2^{-h_t}$. Against any opponent couple the two plays up to their first disagreement, using a maximal coupling of the two action distributions and the same transitions and opponent moves along common histories. The probability of ever disagreeing is at most $\delta$. Every payoff considered lies in $[0,1]$, so this costs at most $\delta$ simultaneously for all the guarantees. The total loss is below $2^{-b}$. The construction for the other player bounds the upper limit by complementation. This completes the proof of Theorem~\ref{thm:strat}.

The same implementation works for sparse tables with rewards in $[0,1]$. Maintain occurrence counts of the state and action triples within a block. At its end these give a sparse sum for the total reward. To compute the rounded update, compare this sum with candidate dyadic thresholds multiplied by the elapsed block length. There are $O(b+1)$ comparisons by binary search. Thus even here the block average needs no dense expansion.

\begin{corollary}[Decreasing weights]\label{cor:weights}
For rewards in $[0,1]$, the online algorithms can guarantee a lower bound $v_s-2^{-b}$ and an upper bound $v_s+2^{-b}$, respectively, for every expected payoff $\E_s\sum_{t\ge1}w_t r_t$ with $w_1\ge w_2\ge\cdots\ge0$, $\sum_t w_t=1$ and $w_1\le 2^{-H'}$. The cutoff exponent $H'$ is computable in binary in polynomial time. The strategies require no knowledge of the weights.
\end{corollary}
\begin{proof}
Use Theorem~\ref{thm:strat}(ii) at precision $b+1$ with cutoff $2^H$. By the usual summation by parts for decreasing weights (see also \cite{Ney}), the payoff is a mixture of $T$-stage averages with masses $T(w_T-w_{T+1})$. Indeed the coefficient of each stage $t$ telescopes to $w_t$, and the masses sum to one by summing these coefficients. The total mass of $T<2^H$ is at most $2^H w_1$. Taking $H'=H+b+1$ bounds the extra loss by $2^{-b-1}$.
\end{proof}

\section{Learning from extremal signs}\label{sec:market}

It remains to prove Lemma~\ref{lem:search}. We give the argument in two parts. This section adapts the finite market and recursive investment proof of \cite[\S6]{OAI}, retaining its experts, constants and potential. We use a relative error allowance in each market, as in Hajiaghayi and Mittal \cite[Eq.~(5.1)]{HM}. Here the allowance is the reciprocal of the total number of probes. Section~\ref{sec:implementation} uses this tolerance to replace a very large population by polynomially many representatives, while keeping the true wealth of every expert. It suffices to control gains uniformly, even when the exact objective would contain a dense range of binary powers.

\subsection{The population and the algorithm}

Let $\mathcal D$ be the demand strings of Lemma~\ref{lem:search}, and let $D$ be the least positive odd integer with $(5/4)^D>2N$. Each expert guesses an ordered four-tuple of slots with one demand string for each occurrence. Repetitions are allowed. In addition it specifies either the threshold zero, or a level $j\in\{0,\ldots,D-1\}$ and a fifth slot and demand, called the pivot. Include all possibilities. With $B=h-a+1$, the population size is
\[
 M=(2N|\mathcal D|)^4(1+2ND|\mathcal D|),\qquad
 |\mathcal D|=\sum_{i=0}^{\min(k,B)}2^i\binom{B}{i}.
\]
These numbers have polynomial bit length and can be computed by the usual binomial recurrence.

At a node at depth $l<D$ there are $l$ ancestral proposals $y^0,\ldots,y^{l-1}$. A zero-threshold expert uses $\tau=0$. A pivot expert with $j<l$ uses $\tau=d_*-y^j_{s_*}$ for its pivot $(s_*,d_*)$. At a proposal $y$ the four options have utilities $d-\tau-y_s$. There is also an outside option of utility zero. A pivot expert with $j\ge l$ has only the outside option. Given feedback $v\in\{-1,1\}^N$, the slot payoffs are $v_s$, and the outside payoff is zero. The gain $g_e$ is the \emph{least} payoff among all utility-maximizing options of expert $e$.

If $U_e$ is the maximum utility of expert $e$, the right derivative of $U_e(y+tv)$ at zero is $-g_e$. Thus at a minimizer of $\sum_e w_e U_e$ for positive wealths $w_e$ the sum $\sum_e w_e g_e$ is nonpositive for every feedback. We allow instead
\begin{equation}\label{eq:tolerance}
 \sum_e w_e g_e\le H^{-1}\sum_e w_e
 \qquad\text{for every feedback }v .
\end{equation}
Here $H$ is the total number of proposals in the following algorithm. Put
\[
 c=2^{-14},\quad \eta=1/16,\quad r=2^{19}+1,\quad
 r_0=r+3072\ceil{\log(M+1)},\qquad
 H=r_0\sum_{j=0}^{D-1}r^j.
\]
Since $D=O(\log(2N))$ and $r$ is constant, $H$ is polynomial.

A node takes an input wealth vector and returns a price vector and a wealth vector. Start at the root with unit wealth per expert. A leaf at depth $D$ returns the coordinatewise median of the ancestral proposals and the unchanged wealth. At an internal node do $r_0$ probes at the root and $r$ elsewhere, in sequence. Each probe does the following.
\begin{enumerate}
\item At current wealth $w$ choose a proposal $y$ satisfying \eqref{eq:tolerance}. Call a child with $y$ appended to the ancestral list and input wealth $cw$. Let its return be $(x,w')$.
\item Query the sign oracle at $x$, obtaining $z$. Use feedback $v_i=\operatorname{sgn}(x_i-y_i)$ if $x_i\ne y_i$, and $v_i=z_i$ otherwise.
\item Update every expert by
\begin{equation}\label{eq:invest}
 w_e\ \gets\ (1-c)w_e(1+\eta g_e)+w'_e .
\end{equation}
\end{enumerate}
Return the coordinatewise median of the children's prices and the final wealth. All medians have odd sample size. In particular the median on a negative slot is the negative of the coordinate median.

The total wealth returned at the root is at most $(1+1/H)^H M\le\exp(1)M$. Indeed the retained part of a probe grows by a factor at most $1+1/H$ by \eqref{eq:tolerance}. By induction a child with $h'$ probes in its subtree grows its part by at most $(1+1/H)^{h'}$. Their sum therefore grows by at most $(1+1/H)^{1+h'}$, and the bound follows by composition.

\subsection{How to follow a consistent hypothesis}

Fix a completed run and a consistent hypothesis on $S$. Give each node a threshold $t\ge0$ and a probability distribution $m$ on $S$, starting with zero and the uniform distribution. A node succeeds if the largest surplus at its returned prices is at most $t$. The threshold description is either zero or the surplus of a specified slot at a specified ancestral proposal. These data are used only in the proof.

At a probe order the slots by decreasing $d_s-y_s$, breaking ties arbitrarily. Place them as successive intervals in $[0,1)$ of lengths $m_s$. Let $\delta=1/5$ and $\gamma=3/16$.
\begin{itemize}
\item A probe is light if the slots of surplus strictly above $t$ have mass at most $\delta$. Pass the same threshold $t'=t$ and description to its child.
\item Otherwise it is heavy. Choose a pivot slot meeting $[\gamma,\delta)$ in positive length and let $t'$ be its surplus at $y$. Then $t'>t$, the mass at or above $t'$ is at least $\gamma$, and the mass strictly above $t'$ is at most $\delta$.
\end{itemize}
In both cases multiply the density on the first $\delta$ of the interval by four, leaving the rest unchanged, and normalize by $1+3\delta$. The resulting child distribution $m'$ is independent of the pivot choice. Pointwise
$(5/8)m\le m'\le (5/2)m$, with the upper factor attained on every slot of surplus strictly above $t'$.

Every leaf succeeds. A slot violating the final threshold at the median would violate it at more than half the ancestral proposals. Since thresholds never decrease, this slot then received the full boost at more than half the levels. Its final mass would exceed
$(5/4)^D/(2N)>1$, using $\sqrt{(5/8)(5/2)}=5/4$.

If a child succeeds, then every slot of surplus at least $t'$ at $y$ has $v_s=1$. Indeed $d_s-x_s\le t'\le d_s-y_s$. Strict movement gives the desired sign. At equality the slot maximizes surplus at $x$ with value $t'\ge0$, so \eqref{eq:cons} gives the sign.

Consider the distribution $\nu$ on experts that samples four slots independently from $m$, takes their true demands and uses the node's true threshold description. When a light probe has a successful child, every such gain is nonnegative, since any maximizing slot option must have surplus at least $t$. In a heavy probe with successful child the gain is one whenever the sample hits a slot at or above $t'$. Indeed then the outside option loses strictly and all maximizing slots get positive feedback. Thus
\[
 \E_\nu g_e\ge 1-2(1-\gamma)^4>1/8,\qquad
 \E_\nu\ln(1+\eta g_e)\ge\epsilon_0:=1/256 ,
\]
using $\ln(1+\eta g)\ge\eta g-\eta^2$ for $|g|\le1$.

\subsection{Paying for a failed child}

A failed child need not supply good feedback. Its return on the invested wealth will compensate the parent. At any node write $\mu_e$ for the ratio of returned to input wealth of expert $e$, and put $L_e=\ln(1+c\mu_e/2)$. By \eqref{eq:invest}, each probe multiplies wealth by $(1-c)(1+\eta g_e)+c\mu'_e$, where a prime refers to its child. Since $(1-c)(1+\eta g_e)<2$, this is at least $(1-c)(1+\eta g_e)(1+c\mu'_e/2)$. Hence
\begin{equation}\label{eq:bonus}
 L_e\ge-\ln(2/c)+
 \sum_{\text{probes}}\bigl[\ln(1-c)+\ln(1+\eta g_e)+L'_e\bigr].
\end{equation}

We need to compare a child's average bonus with an average at its parent. At depth $l$, augment $\nu$ to a measure $\pi$ by reserving mass $2^{l-j}$ for every level $l\le j<D$. In the level-$j$ reserve draw all five slots independently from $m$ with true demands and specify pivot level $j$. The reserves have zero gain at this node, and $\pi$ has mass at most three.

At each probe we can choose the pivot, when needed, so that
\begin{equation}\label{eq:transfer}
 \sum_e\pi'_e L'_e\le C\sum_e\pi_e L'_e,\qquad C=80(5/2)^4=3125 .
\end{equation}
For a heavy probe first draw a point uniformly in $[\gamma,\delta)$. Its slot distribution is bounded by $80m$ since the band has length $1/80$. The four draws from $m'$ cost a further factor at most $(5/2)^4$, so in expectation the child's current measure is dominated by $C$ times the parent's level-$l$ reserve. For a light probe compare directly to the parent's current measure. Each remaining reserve costs a factor at most $2(5/2)^5<C$ relative to the matching parent reserve. These parent classes are disjoint. As the nonnegative bonuses $L'_e$ were fixed by the run, some pivot realizes \eqref{eq:transfer}. We may choose these pivots from the root down.

Inductively, if a node with $T$ probes fails then $\sum_e\pi_e L_e\ge T/1024$. Leaves always succeed. For a failed child the induction hypothesis and \eqref{eq:transfer} give a contribution at least $r/(1024 C)$ to the parent average of $L'_e$. Even after adding $\ln(1-\eta)$ this exceeds $\epsilon_0$. Successful children contribute nonnegative bonuses, and the log gains already pay $\epsilon_0$ at successful heavy probes. A majority of successful light probes would imply success by the median. Thus in case of failure at least half the probes are heavy or have failed children. Averaging \eqref{eq:bonus}, using $\ln(1-c)\ge-2c$, gives
\[
 \sum_e\pi_e L_e\ge T\epsilon_0/2-6cT-3\ln(2/c)\ge T/1024
\]
for $T\ge r$. At the root the total wealth bound implies $\mu_e\le\exp(1)M$ and $L_e\le\ln(1+M)$. Root failure would give $r_0/1024\le3\ln(1+M)$, contrary to the choice of $r_0$. This proves success for every consistent hypothesis under \eqref{eq:tolerance}.

\section{Implementing the market on sparse strings}\label{sec:implementation}

We now construct a proposal satisfying \eqref{eq:tolerance}. Two issues must be handled together. The population is too large to enumerate, and even one exact bid may have an exponentially long binary expansion. We represent populations by counts in a fixed number of directions and preserve sparsity when computing a price vector.

\subsection{Cells of equal wealth}

Use the cell subdivision of \cite[\S6.6]{OAI}. Group experts by everything except their demand strings. There are polynomially many groups. Write $b_1,\ldots,b_q$ for the values of the strings in one group, $q=4$ or $5$. Every comparison between options tests a threshold in one of the directions
\[
 b_i,\qquad b_i-b_j\quad(i<j).
\]
Indeed the common shift cancels between two slot options. With an active pivot at level $j$, option $i$ ties the outside option when $b_i-b_5=y_{s_i}-y^j_{s_*}$. Passing to a sibling subtree can change the ancestral price $y^j_{s_*}$, but the cut is still in direction $b_i-b_5$. There are at most fifteen directions.

Retain the option comparison cuts from every proposal across the entire recursion tree. For each group and direction split the line into singleton thresholds and intervening open intervals. A cell specifies one part in each direction. The $H$ proposals add at most $10H$ cuts per group in total, so even the product subdivision has polynomial size. We count tuples of strings, with multiplicities when different strings have equal values.

Within a cell the sets of maximizing options at all past proposals agree. Store the common per-expert wealth once per cell. Insert each proposal's cuts before entering its child. At every refinement copy the current and suspended ancestor data to each subcell. On return the parent wealth $w_e$, child wealth $w'_e$ and gain $g_e$ are thus constant on each refined cell, so \eqref{eq:invest} applies cell by cell.

All coefficients used for wealth are fixed dyadics. The exponent of a common denominator grows by at most a constant per arithmetic layer, since addition takes the larger of the two denominator exponents. The number of layers is polynomial in $H$, and the total wealth bound applies also to partial runs. Hence the stored wealths have polynomial bit length.

\subsection{Counting and selecting}

We give details for thresholds that are sparse dyadics of polynomial description length. The price bound below will justify this condition inductively.

\paragraph{Counting a cell.}
Keep at most two endpoint comparisons per direction and collect the signed digits of each endpoint. Let $[p_{\min},p_{\max}]$ be the smallest interval containing $[a,h]$ and every nonzero digit position of every endpoint. Scan this interval from low to high. Outside $[a,h]$ the guessed digits are zero, while endpoint digits and carries are processed as usual.

For each comparison subtract the endpoint from the direction. Add the current signed digits of this difference to the incoming carry to obtain $u$. Emit $u\bmod 2$ in $\{0,1\}$, flag whether any bit emitted so far is nonzero, and continue with carry $\floor{u/2}$. After position $p_{\max}$ the difference equals the final carry times $2^{p_{\max}+1}$ plus the nonnegative remainder encoded by the emitted bits, strictly less than $2^{p_{\max}+1}$. A negative carry therefore gives a negative difference, and zero carry with no nonzero bit gives equality. Every other case is positive.

The carries stay bounded by an absolute constant, since each update adds at most three signed digits before halving. Track all comparisons at once and one counter in $\{0,\ldots,k\}$ for the occupied positions of each string. Start with zeros and forbid counter overflow. The number of automaton states is polynomial since $q$ and the number of comparisons are bounded constants. Count paths by a transition matrix whose entries count the possible digit tuples for the transition. The final tests of signs and equalities select the accepting states.

Only range boundaries and nonzero endpoint positions interrupt blocks of identical transitions. Across a block of length $L$ use repeated squaring with binary $L$. From any starting state a path uses at most $k$ nonzero digits per string. Thus entries of the block product and the powers used to compute it are bounded by $(2L+2)^{q(k+1)}$, with polynomial bit length. The same reasoning applies across multiple blocks using their total length.

A positive count gives an actual tuple. Choose compatible start and end states for each block by the matrix products, then bisect each block and select a compatible intermediate state. If the occupied-position counters agree at both ends, the guessed digits on the entire block are zero and no descent is needed. Otherwise each recursion depth has at most $qk$ disjoint subblocks carrying nonzero guesses. This recovers a sparse witness in polynomial time.

\paragraph{Selecting a rank without scanning the positions.}
For one direction add $2^{h+3}$ to make a nonnegative key. The unshifted magnitude is less than $2^{h+2}$, so the key fits in positions $h+3,\ldots,a$. Each key is a sum of at most $2k+1$ signed powers. Its usual binary string has $O(k+1)$ runs of equal bits. Indeed after collection the carry in conversion to ordinary bits is either zero or $-1$, and stays constant across each stretch of empty positions.

A specified initial bit string defines a half-open interval of keys. Intersecting with this interval or counting keys below one of its ends uses the cell counter with the constraint in this direction tightened. A run of ones is a difference of two powers, so every prefix with few runs has short endpoints. For any given rank, including multiplicities, two cumulative counts decide whether the rank belongs to the interval of a prefix.

Determine the first bit by one comparison of ranks. Given the prefix already found and the next bit, test whether that bit repeats for at least $s$ positions by appending $s$ copies and testing membership of the rank. The predicate is monotone in $s$, so binary search determines the run length using $O(\log(h-a+5))$ tests. Switch bits and continue to the last position. This selects any desired direction value in polynomial time, including when a run has exponential length.

\subsection{Representative markets}

We adapt the quantile partition and uniform error estimate of \cite[Lemmas~9.6--9.7]{HM}. Here the directions include both guesses and their differences, so their joint law in a cell need not be a product. We use marginal quantiles only to define cuts. The representative of a joint part must be a feasible tuple and receives the true mass of that part.

Set $J=64H$. For each nonempty cell of $m_0$ tuples, in each direction isolate as singletons the values at ranks
\[
 \ceil{j m_0/J},\qquad 1\le j\le J .
\]
Between these values every open bin contains at most $m_0/J$ tuples, since a longer consecutive stretch of ranks would include a selected rank. This also holds at the ends and in the presence of repeated keys. Refine jointly over the directions. In each nonempty part choose an actual tuple and give it weight equal to the count of that part times the common wealth. The number of representatives is polynomial. Use these additional cuts only in this proposal's calculation. The persistent subdivision records just the comparisons at the proposal finally chosen.

For any fixed proposal and feedback, the gain of a tuple can differ from that of its representative only if an option comparison varies on its part. Each pairwise comparison can vary only inside one open bin in its direction. The union of the affected parts therefore has at most $10m_0/J$ tuples, since there are at most five options. Each gain changes by at most two. Summing over the cells, the discrepancy between the two weighted gain sums is at most $20/J$ times total wealth, uniformly in the proposal and feedback. Minimizing the representatives' weighted maximum utilities now gives \eqref{eq:tolerance} by the directional derivative argument.

\subsection{Computing and lifting a vertex}

Introduce a height for each representative, constrained to dominate zero and all its slot utilities, and minimize the weighted sum of the heights. The constraint matrix has entries $0,\pm1$ and the objective has ordinary polynomial bit length. Only the right hand sides may have a large range of binary positions.

For any bid intercepts, including the compressed ones below, the optimal face is nonempty and bounded. Indeed, zero prices and sufficiently large heights are feasible. On any objective sublevel set all heights are bounded since they are nonnegative with positive weights. For each signed slot the zero-threshold group repeating that slot four times supplies at least one representative. The constraints for the two signs thus bound each price from both sides.

\paragraph{Compress the gaps.}
Let $P$ be the number of variables and $T$ the largest number of signed terms in a right hand side. Choose an integer $B$ of polynomial magnitude with
\[
 2^B>2(P+1)!(T+1).
\]
Sort the distinct exponents in all right hand sides, translate the smallest to zero, and replace each successive gap $g$ by $\min(g,B)$ everywhere. This gives ordinary polynomial-sized right hand sides.

For any nonsingular basis, each constraint residual at its solution, multiplied by the basis determinant, is a bordered determinant. Expanding it gives an integer linear combination of right hand sides with sum of absolute coefficients at most $(P+1)!$. Split the original ordered positions at gaps greater than $B$. Compression rescales each block sum by a positive factor and leaves a gap of exactly $B$ between adjacent blocks.

If all block sums vanish, the residual stays zero. Otherwise, in either encoding let $p$ be the lowest position of the highest block with nonzero sum. Its magnitude is at least $2^p$ by integrality, and every lower term has exponent at most $p-B$. Hence
\[
 \left|\text{sum of all lower blocks}\right|
 \le (P+1)!\,T\,2^{p-B}<\tfrac12\,2^p .
\]
The highest nonzero block determines the sign in both encodings. The basis determinant is unchanged, so all residual signs, including tightness, are preserved.

Apply polynomial bit-time rational linear programming to the compressed problem, taking an optimal vertex. For example, successively minimize the coordinates on the bounded optimal face, fixing each optimum. The successive faces have vertices of the original compressed polyhedron, so the fixed numbers have polynomial bit length by Cramer's rule. Choose independent tight rows from the original constraints at this vertex. Solving this basis with the uncompressed right hand sides gives a feasible vertex with exactly the same active rows. It is optimal because the objective and the active normals are unchanged. In particular the normal-cone certificate of optimality transfers even at a degenerate vertex.

\paragraph{Why the lifted prices stay sparse.}
We track the number and positions of terms in the vertex argument of \cite[\S6.6]{OAI}. At an optimal vertex each height equals a maximum utility. The ties among the maximizing options determine the price coordinates uniquely. Otherwise one could vary the prices slightly in both directions preserving these ties, moving each height affinely with any active option. Inactive inequalities remain slack on a short segment, contradicting extremality.

A tie between two slots has the form $y_i=\pm y_j+B'$ where $B'$ is a signed difference of two current guesses. The pivot shift cancels. In a connected component of these relations, a spanning tree expresses each price as a signed root price plus at most $N-1$ differences. If a tie with the outside option occurs, it fixes one price as a signed guess, or a signed difference of guesses plus a single signed ancestral price. Choose that coordinate as the root. Otherwise some remaining relation fixes twice the root price by a sum of $O(N)$ current differences, since the root is uniquely determined. This also covers a relation between opposite slots of the same coordinate.

Consequently each price can be recovered directly from the lifted ties. It uses $O(N)$ current guesses and at most one earlier price with coefficient $\pm1$. Division by two applies only to sums of current guesses. Following ancestors for at most $D$ levels gives $O(DNk)$ terms, magnitude $O(DN2^h)$ and no position below $a-1$. Medians just copy coordinates. This proves inductively the size bounds for every threshold used by the counters and completes Lemma~\ref{lem:search}.

\end{document}